\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor,fancyhdr,tikz}
\definecolor{ink}{HTML}{155962}
\definecolor{rust}{HTML}{AA4428}
\usepackage[colorlinks,allcolors=ink,pdfauthor={Adam Guetz},pdftitle={Pair Recovery in Rank Four Beyond Eight Labels}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newcommand{\pos}{\mathrm{Gr}_{>0}}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\tr}{\mathsf T}
\newcommand{\one}{\mathbf 1}
\date{December 18, 2026}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Pair Recovery in Rank Four\\[3pt] Beyond Eight Labels}\\[10pt]
Adam Guetz\quad $\cdot$\quad Learned Response Labs\\[3pt]
{\small \href{https://orcid.org/0000-0003-0105-4628}{0000-0003-0105-4628}\quad $\cdot$\quad \csname @date\endcsname}
\end{center}
\begin{abstract}
Two distinct positive four-planes on eight labels can have identical
participation ratios under every rescaling of two columns. We give a
computer-assisted proof candidate that this ambiguity disappears for
every $n\ge9$. In fact, the entrywise absolute value of the orthogonal
projector determines the plane, even when some entries vanish.
On thirteen consecutive labels a local sign argument suffices. Two
finite searches cover the smaller sizes. For $n\ge14$ a fixed design
uses at most $21n-20$ scalar readings. Single-column experiments leave
positive-dimensional families indistinguishable.
\end{abstract}

\section{When two columns suffice}
Let $W\in\pos(4,n)$ be the row space of a real matrix whose increasing
maximal minors $p_I$ are positive. Label its columns $0,\ldots,n-1$.
After scaling by known factors $x_i>0$, observe the single number
\[
 R_W(x)=\frac{(\sum_I p_I x^I)^2}{\sum_I p_I^2(x^I)^2},
 \qquad x^I=\prod_{i\in I}x_i .
\]
This is the reciprocal collision probability for two independent draws
from the rescaled minor weights. It is unchanged by a common factor in
the minors. The \emph{arity} of a reading counts the factors different
from one. A pair experiment allows arity at most two.

\begin{theorem}\label{main}
For $n\ge9$, let $K,L$ be the orthogonal projectors of two points of
$\pos(4,n)$. If $|K_{ij}|=|L_{ij}|$ for all $i,j$, then $K=L$.
The minimum worst-case arity for participation recovery is two.
Both conclusions hold also in rank $n-4$.
\end{theorem}

At eight labels the example of \cite{tcp} has equal pair readings
but different triple readings. The obstruction there uses complementation
of four-subsets. At nine labels the conclusion concerns \emph{every}
pair of positive four-planes, without assuming a relation between
their deletions.

The projector statement is stronger than needed. Squared minor
probabilities give its diagonal and absolute entries from their first
two inclusion moments. The missing signs are the main issue.
We settle them first, then give the scalar design in
Section~\ref{design}. All results concern exact labeled observations
on the strictly positive cell.

The key step for large $n$ is to use a short interval of the original
projector. Its determinant signs come from the ambient frame.
Thirteen consecutive labels determine their own signs, and six of
those labels then serve as anchors for every other column. For the
four smaller sizes we use the full projector equations instead.
\newpage

\section{Signs on an interval}
Take row-orthonormal frames $U,V$ with positive increasing maximal
minors, columns $u_i,v_i$, and $K=U^\tr U$, $L=V^\tr V$. Every four
columns in either frame are independent. Extend indices by
$u_{i+n}=-u_i$ and similarly for $V$. A cyclic shift with this
convention preserves positivity since a wrapped column passes three
others in a maximal minor.

Suppose absolute values agree on a principal block of consecutive
labels. Mark $ij$ when $K_{ij}\ne L_{ij}$ on that block. The binary
matrix $B$ of marks is symmetric with zero diagonal. A mark negates a
nonzero entry. We derive conditions inherited by shorter intervals.
In particular we never square a restricted block as if it were a
projector.

\begin{lemma}\label{mixed}
Consecutive edges are unmarked. For disjoint consecutive pairs
$(i,i+1),(j,j+1)$, at most one of
\[
 \{ij,(i+1)(j+1)\},\qquad \{i(j+1),(i+1)j\}
\]
contains an odd number of marks.
\end{lemma}
\begin{proof}
For ordered lists $I,J$ of the same length $s$, exterior
Cauchy--Binet gives
\[
 \det K_{I,J}=\sum_{|T|=4-s}\det U_{I,T}\det U_{J,T}.
\]
Indeed, the wedges of $4-s$ columns indexed by increasing $T$
resolve the identity on that exterior power since $UU^\tr=I$.
Apply this identity to the Hodge duals of the two $s$-fold wedges.
For adjacent singletons the two sorting signs agree in every nonzero
term. For disjoint consecutive pairs each member of $T$ crosses
either two or zero members of a pair. Disjoint completions exist, so
\[
 K_{i,i+1}>0,\qquad
 K_{ij}K_{i+1,j+1}-K_{i,j+1}K_{i+1,j}>0 .
\]
The same holds for $L$. Two odd parities would negate the determinant,
including when one product vanishes.
\end{proof}

\begin{lemma}\label{variation}
Each row of $B$, including the diagonal zero, changes at most six times
along the interval.
\end{lemma}
\begin{proof}
In a positive rank-$r$ frame a nonzero linear functional on the columns
has at most $r-1$ sign changes even after arbitrary fills of zeros.
Otherwise $r+1$ alternating positions contradict their alternating
dependence by maximal minors. At least one evaluation there is nonzero
by independence. See \cite{karp} for the sign-variation setting.

Read row $i$ of $K$ in the signed window starting at $i$, omitting
the diagonal. Apply this bound also to $D(I-K)D$ in that window,
where $D_{jj}=(-1)^j$. Complementary minors give a positive
$(n-4)$-plane since the alternating signs cancel the sorting signs up
to a global orientation. With compatible fills the two sequences
differ by alternating signs, so their changes sum to $n-2$. The bounds
$3$ and $n-5$ force equality. Compare $K,L$ using common fills at
shared zeros. Their discrepancy changes at most six times, and both
neighbors agree across frames. Inserting the diagonal zero and
restricting to the interval preserves the bound.
\end{proof}
\newpage
\section{From local agreement to all labels}
A cut consists of all edges between the two parts of a partition.
We allow the empty cut. The next restrictions use the orientations
of the two frames.

\begin{lemma}\label{five}
On any five labels the marked edges cannot form a nonempty cut,
or a cut plus one edge within a part.
\end{lemma}
\begin{proof}
Switch signs on the $V$ columns in one part. Toggling the cut in the
graph leaves every formally unmarked entry in agreement, even at
zeros. For a cut the two lists now have identical Gram matrices.
An isometry aligns them, so orientation forces all products of four
switches to coincide. Exchanging one label makes all switches equal.

In the second case align the three columns away from the extra edge.
The endpoints have matching tangential projections onto their span
and matching absolute normal heights. For each endpoint the relative
sign of its height is the determinant of the aligning map times the
three anchor switches times its own switch. The endpoints have equal
switches, so their normal product is preserved. Their inner product
therefore agrees, contradicting the original nonzero mark within a part.
\end{proof}

\begin{lemma}\label{rect}
On any rectangle of four rows $I$ and four columns $J$, if
$B_{ij}=a_i+b_j\bmod 2$, then $\sum_{i\in I}a_i+\sum_{j\in J}b_j$
is even.
\end{lemma}
\begin{proof}
For increasing lists, $\det K_{I,J}=\det U_I\det U_J>0$, also for
overlapping sets. The stated switches take the block to $L_{I,J}$,
whose determinant is positive too.
\end{proof}

\begin{prop}\label{local}
Absolute agreement on thirteen consecutive labels implies signed
agreement on that block.
\end{prop}
\begin{proof}
The interval enumeration in Appendix~\ref{checks} gives the following
numbers of labeled graphs satisfying Lemmas~\ref{mixed}--\ref{rect}.
The endpoints are not treated as neighbors.
\begin{center}\small
\begin{tabular}{@{}lrrrrrrrrrrrr@{}}
\toprule
Length &2&3&4&5&6&7&8&9&10&11&12&13\\
Graphs &1&2&6&22&101&556&3188&6606&4404&1312&378&1\\
\bottomrule
\end{tabular}
\end{center}
The empty graph always qualifies. It is the only one at length thirteen.
\end{proof}

Align the columns on this block by an orientation-preserving isometry.
For a further pair of columns $x,y$ of equal length it suffices to
know absolute agreement against six aligned anchors. Each anchor
annihilates $x+y$ or $x-y$. Four annihilating $x+y$ give $x=-y$,
impossible by orientation with any three anchors. Hence three
independent anchors annihilate $x-y$. The common projection, length
and oriented height give $x=y$. This settles the projector assertion
for every $n\ge13$.

\newpage
\section{The four smaller sizes}\label{small}
Now suppose $9\le n\le12$ and absolute agreement holds everywhere.
At these sizes the graph tests alone leave alternatives. We use the
projector equations on the full label set to couple their signs.

\subsection{Path sums and diagonal comparisons}
Write $S=2K-I$, $T=2L-I$. Their common diagonal is denoted by $d_i$.
For $i\ne j$, the equation $S^2=I$ gives
\begin{equation}\label{path}
 (d_i+d_j)S_{ij}+\sum_{k\ne i,j}S_{ik}S_{kj}=0.
\end{equation}
If $S_{ij}=0$, adding and subtracting the corresponding equation
for $T$ separates the two-step products according to the parity of
their marks. Each class sums to zero. Its nonzero terms must be absent
or have both signs.

If $S_{ij}\ne0$, multiply each equation by its own direct entry
and put $w_{ijk}=S_{ij}S_{jk}S_{ki}$. Call a triangle \emph{changed}
if its product is nonzero and its number of marks is odd.
Subtraction and addition give respectively
\begin{align}
 \sum_{k:\,ijk\ \mathrm{changed}} w_{ijk}&=0,\label{odd}\\
 (d_i+d_j)S_{ij}^2&=-\sum_{k:\,ijk\ \mathrm{even}}w_{ijk}.\label{even}
\end{align}
Apply the two-sign test to \eqref{odd}. An empty nonzero support on
the right of \eqref{even} gives $d_i=-d_j$. Positive terms alone
give $d_i<-d_j$ and $d_j<-d_i$, and negative terms alone reverse
these inequalities. A cycle with a strict comparison among the $2n$
symbols $\pm d_i$ is impossible.

\subsection{Enumeration}
For each $n$ we count nonempty cyclic mark graphs up to rotations
and reversal, then unordered pairs of binary sign assignments.
The next count includes choices of zero positions. The last two
columns apply the path and diagonal tests. Appendix~\ref{checks} gives the
enumeration rules, including the different filters used at nine labels.
\begin{center}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$n$ & Orbits & Binary pairs & With zeros & Paths & Diagonals\\
\midrule
9 &127&113,890&222,533&2,001&65\\
10&69&110,388&390,992&3,562&0\\
11&36&16,385&16,385&2,745&1\\
12&27&131,800&135,104&33,340&0\\
\bottomrule
\end{tabular}
\end{center}
This leaves sixty-six cases. For each we will combine the equations
\eqref{odd} across edges. Such a combination can rule out a sign pattern
even when each individual sum contains both signs.

\newpage
\section{A certificate on triangles}\label{tri}
Give each edge $e$ a real weight $y_e$. Sum \eqref{odd} against these
weights. A changed triangle $f$ has three nonzero edges, so it contributes
once at each edge. Thus
\[
 0=\sum_{f\ \mathrm{changed}}|w_f|\,c_f,\qquad
 c_f=\operatorname{sign}(w_f)\sum_{e\subset f}y_e.
\]
It suffices to exhibit $c_f\ge0$ throughout with one strict inequality.
There is no comparison of magnitudes between distinct triangles.

\paragraph{Eleven labels.}
The sole remaining pattern has no zero entries. Write
$\delta(i,j)=\min(|i-j|,11-|i-j|)$. The marks are precisely the pairs
at distances three and four. The first sign matrix is negative at
ordinary differences $3,4,5,9,10$ and positive elsewhere. Use the
following weights.
\begin{center}
\begin{minipage}{.43\linewidth}\centering
\begin{tikzpicture}[scale=.87]
\foreach \i in {0,...,10} {
 \coordinate (p\i) at ({90-360*\i/11}:1.64);
}
\foreach \i in {0,...,10} {
 \pgfmathtruncatemacro{\j}{mod(\i+2,11)}
 \pgfmathtruncatemacro{\k}{mod(\i+3,11)}
 \draw[rust,dashed,line width=.7pt] (p\i)--(p\j);
 \draw[ink,line width=.8pt] (p\i)--(p\k);
}
\foreach \i in {0,...,10} {
 \fill (p\i) circle(1.6pt);
 \node[font=\scriptsize] at ({90-360*\i/11}:1.94) {\i};
}
\end{tikzpicture}
\end{minipage}
\begin{minipage}{.53\linewidth}
\[
 y_{ij}=\begin{cases}
  \color{ink}+1&\delta(i,j)=3,\\
  \color{rust}-1&\delta(i,j)=2,\\
  0&\text{otherwise}.
 \end{cases}
\]
\small Solid chords have weight $+1$ and dashed chords have weight
$-1$. The diagram shows the certificate. The marks themselves have distances three and four.
\end{minipage}
\end{center}
Sort the three positive arc gaps around the cycle. They sum to eleven.
A forward signed arc is negative at lengths $3,4,5,9,10$. Multiply
the three signs and negate once for the wrap. The six changed types give
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Gaps & $(1,2,8)$ & $(1,4,6)$ & $(2,2,7)$ & $(2,3,6)$ & $(2,4,5)$ & $(3,4,4)$\\
\midrule
Product sign & $-$ & $+$ & $-$ & $+$ & $-$ & $+$\\
Edge sum & 0&0&$-2$&0&$-1$&1\\
$c_f$ &0&0&2&0&1&1\\
\bottomrule
\end{tabular}
\end{center}
Of the 110 changed triangles, 44 have strictly positive coefficients.
This excludes the pattern.

\paragraph{Nine labels.}
The supplement gives one integer vector of 36 weights for each of the
65 cases. Four cases have a zero edge. The verifier checks the key of
each case, evaluates the displayed inequality on every changed triangle,
and requires strictness somewhere in each case. All 65 pass. Together
with Proposition~\ref{local} this finishes the rank-four projector
argument, subject to the finite checks detailed below.
\newpage
\section{Recovering a plane from scalar readings}\label{design}
We include the decoding argument of \cite{agr,tcp} to specify exactly
what must be measured. In rank $k$ let
\[
 P(x)=\frac{\sum p_I x^I}{\sum p_I},\qquad
 Q(x)=\frac{\sum p_I^2(x^I)^2}{\sum p_I^2}.
\]
Then $R_W(x)/R_W(\one)=P(x)^2/Q(x)$. The coefficients in the
expansions of $P$ in $x_i-1$ and $Q$ in $x_i^2-1$ are inclusion
probabilities for the two normalized laws. For the second law,
Cauchy--Binet gives
\[
 \sum_I\det(U_I)^2\prod_{i\in I}(1+z_i)
 =\det(I_k+U\diag(z)U^\tr)=\det(I_n+\diag(z)K).
\]
Thus singletons give $K_{ii}$ and pairs give $K_{ii}K_{jj}-K_{ij}^2$.
For a determinantal process, cycle products generally carry further
sign information \cite{cycles}. Here the order and orientation supply
constraints that make these pair data sufficient.

\paragraph{Four readings on a line.}
With the other coordinates fixed, the response is
$(a+bt)^2/(c+et^2)$ with positive coefficients. Its negative real zero
gives $a/b$, hence all ratios of $P$ on the line. Four distinct positive
inputs determine the function. Otherwise cross multiplication gives
a nonzero polynomial
\[
 (1+ut)^2(1+vt^2)-C(1+wt)^2(1+zt^2)
\]
with positive parameters and four positive roots. Its coefficients must
alternate. Exchange candidates to make $1-C>0$. Then $u<Cw<w$ and
$uv<Cwz$, contradicting $u^2v>Cw^2z$.

\paragraph{Design.}
Measure the baseline and factors $2,3,4$ on the first $n-1$ singleton
lines. Both singleton lists sum to $k$, determining the last entries.
For each selected pair set one factor to 2 and read the other at
$2,3,4$. Its value at 1 and the corresponding $P$ are already known.
Recover $P,Q$ at $(2,2)$ and subtract lower-order terms to obtain
both pair coefficients. Each list of pair probabilities incident to
a label sums to $(k-1)$ times its singleton probability. Hence we may
omit $n$ pairs forming a triangle with pendant edges, solving first
at leaves and then around the odd cycle. This costs $3\binom n2-2$.

For $n\ge14$ use all 78 pairs on the first thirteen labels and six
anchors there against each further label except the last. The alignment
after Proposition~\ref{local} recovers all but that column. Its outer
product is $I_4-\sum_{i<n-1}u_i u_i^\tr$, and orientation fixes its
sign. The count is $1+3(n-1)+3(78+6(n-14))=21n-20$.

\paragraph{Sharpness and duality.}
All singleton readings factor through the baseline and two singleton
lists with fixed sums. The smooth map into $2n-1$ coordinates has
local fibers of dimension at least $4(n-4)-(2n-1)=2n-15$ on patches
of maximal rank. Finally alternating complementation takes $K$ to
$D(I-K)D$ and complements the minor labels. Reciprocal scaling
preserves the response under this correspondence since a common
factor cancels. This gives both assertions in the dual rank.
\newpage

\section{Why eight and nine differ}
For four-planes the change between eight and nine labels can be read
directly in the two inclusion laws. At eight labels let $I$ be a
random four-set under either law and suppose every singleton has
probability $1/2$. Then
\[
 \Pr(i,j\in I^c)=1-\Pr(i\in I)-\Pr(j\in I)+\Pr(i,j\in I)
               =\Pr(i,j\in I).
\]
If this balance holds for both laws, alternating complementation
preserves both lists of pair probabilities and the baseline, hence
every pair reading. The construction in \cite{tcp} supplies such a
plane distinct from its mate. Three columns suffice there by the
same reference.

At nine labels the singleton probabilities sum to four, so they
cannot all equal $1/2$. That rules out this particular mechanism.
Theorem~\ref{main} rules out every other pair ambiguity on the
strictly positive cell as well.

\paragraph{Scope.}
The argument gives exact identification. It does not give a uniform
error bound for noisy observations, establish rigidity of boundary
planes, or determine the minimum number of scalar readings.
This preprint presents a computer-assisted proof candidate pending
external mathematical review.

\paragraph{A question in rank five.}
For five-planes on eleven labels the variation argument gives at
most eight changes per discrepancy row. The determinant test uses
five rows and five columns, and the switching argument uses six
labels. These necessary conditions come from the same geometry.

Do the entrywise absolute values of the orthogonal projector
determine every strictly positive five-plane on eleven labels?
An affirmative answer would give recovery from pair readings.
A counterexample would still have to match the ordinary inclusion
probabilities and the baseline to give a participation collision.

{\small\paragraph{A note on process.} Learned Response Labs is a research collaboration between the author and AI systems. The author designed and directed the research program. OpenAI Codex generated most of the proofs, text and verification software for this paper. The companion results used here were developed with OpenAI Codex and Anthropic Claude Code. The finite arguments received separate automated review. A separate OpenAI Codex session reviewed the final assembly. The author takes responsibility for the decision to circulate this work. The results are proof candidates pending external mathematical review.\par}

\newpage
\appendix
\section{Reproducing the finite arguments}\label{checks}
Run \texttt{sh supplement/check.sh} with GNU C++17 and Python 3.10 or
later. No floating-point solver is used. The two directories retain
different encodings. Each includes a second enumeration and a check
that deliberately corrupted data are rejected.

\paragraph{Intervals.}
In \texttt{interval/graphs.cpp} join two graphs of length $m-1$
whose overlap of length $m-2$ agrees. Only the endpoint bit remains
free, fixed to zero at length two. Check the new consecutive pairs,
the cuts and cuts plus one within-part edge on five-sets, the six-change
bound and the rectangles. For each four-row choice, XOR every column
with its first bit. Group by the remaining three bits. At size four,
the type weight plus the sum of the four original first bits must be
even by Lemma~\ref{rect}. At larger sizes exchange forces identical
first bits and even type weight. This covers all factorizable rectangles.
The second search appends every possible last row with neighbor bit
fixed. It checks the five-set rule by switching the neighbors of each
pivot. Every graph switchable to at most one edge has an isolated
pivot after switching, determining the switch up to reversal.

\paragraph{Cycles.}
At sizes ten to twelve impose also the wrap conditions of
Lemma~\ref{mixed}, discard the empty graph and keep one representative
under signed shifts and reversal. Reduce only the graph. Generate both
symmetric sign matrices afresh, one obtained from the other by flipping
the marks. Keep one order of the pair. Require three changes per signed
off-diagonal row as in Lemma~\ref{variation} and a positive summand
in every strict mixed determinant. Start with positive natural fills
of shared zeros. Test every subset of common positive nonneighbor
edges as possible zeros, checking every filling in each affected row
and retaining an actual positive summand in each determinant. The
second search builds ternary rows from their three transition positions
with negative natural fills. A free zero must lie between opposite
signed neighbors, and two adjacent zeros would permit different
variation counts. The two searches test \eqref{path}--\eqref{even}
by bit operations and direct products respectively. They detect strict
cycles by transitive closure and repeated relaxation respectively.

\paragraph{Nine labels.}
Here \texttt{nine/} uses adjacency, mixed and five-set graph tests,
giving 1,641 graphs including the empty graph. Encode gaps $h=2,3,4$
from start $i$ by bit $9(h-2)+i$ in forward signed order. The three
keys in \texttt{separators.txt} are the mark mask, first negative-sign
mask and zero mask. The 36 edge weights follow in lexicographic order.
Use positive forward fills and reverse wrap signs in natural order.
Require both binary words to pass for all zero fillings. One search
prunes a required zero sum when a permanent term lacks any possible
opposite. The other scans all $2^{27}$ masks and tests complete
supports. Both give 207,138 individual words and the same 65 final
keys. The integer verifier checks both outputs against the same file. The verifier rejects
a missing key and a zeroed vector of weights. In the interval
suite the negative control alters the eleven-label graph.
\end{document}